\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[margin=26mm,top=25mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{booktabs,enumitem,tikz,fancyhdr}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{RGB}{20,48,76}
\definecolor{sea}{RGB}{0,99,101}
\definecolor{rust}{RGB}{163,64,41}
\definecolor{bluearc}{RGB}{31,86,150}
\definecolor{slate}{RGB}{74,96,115}
\newcommand{\papername}{A Combinatorial Subexponential Algorithm for Bipartite Exact Matching}
\newcommand{\byline}{Yuya Ryuzaki}
\usepackage[unicode,pdfdisplaydoctitle=true,bookmarksnumbered=true,colorlinks=true,
  linkcolor=sea,citecolor=sea,urlcolor=sea]{hyperref}
\hypersetup{pdftitle={\papername},pdfauthor={\byline},
 pdfsubject={Deterministic algorithms for bipartite Exact Matching},
 pdfkeywords={Exact Matching, bipartite graphs, expanders, augmenting paths, subset sums}}
\title{\papername}
\author{\byline}
\date{December 21, 2026}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3ex plus -.8ex minus -.3ex}{1.4ex plus .2ex}{\normalfont\Large\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-2.4ex plus -.6ex minus -.25ex}{1ex plus .2ex}{\normalfont\large\bfseries\color{ink}}}
\makeatother
\newtheoremstyle{statement}{8pt plus 2pt}{8pt plus 2pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{statement}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\setlist[enumerate]{leftmargin=1.85em,itemsep=3pt,topsep=5pt,parsep=0pt}
\setlist[itemize]{leftmargin=1.5em,itemsep=3pt,topsep=4pt,parsep=0pt}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\secname}[1]{Section~\ref{#1}}
\newcommand{\thm}[1]{Theorem~\ref{#1}}
\newcommand{\lem}[1]{Lemma~\ref{#1}}
\newcommand{\prop}[1]{Proposition~\ref{#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{doi:\detokenize{#1}}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\newcommand{\heading}[1]{{\sffamily\bfseries\color{ink}#1}}
\newcommand{\loc}{\mathsf{Local}}
\newcommand{\run}{\mathsf{Stage}}
\newcommand{\WL}{\mathcal W}
\newcommand{\Emax}{E_*}
\newcommand{\sL}{\mathcal L}
\newcommand{\sR}{\mathcal R}
\newcommand{\markhead}[1]{\par\smallskip\noindent{\bfseries\color{sea}#1}\enspace}

\newcommand{\op}[1]{\textsf{\textbf{#1}}}
\newcommand{\lnum}[1]{\makebox[1.6em][r]{\color{slate}\scriptsize #1}\hspace{.7em}}
\newcommand{\figref}[1]{Figure~\ref{#1}}
\newcommand{\algref}[1]{Algorithm~\ref{#1}}
\newcounter{algorithm}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{18}{22}\selectfont\bfseries\color{ink}
 A Combinatorial Subexponential Algorithm\\[3pt]
 for Bipartite Exact Matching\par}
\vspace{11pt}
{\large\byline\par}
\vspace{4pt}
{\small December 21, 2026\par}
\end{center}
\begin{abstract}
We give a deterministic combinatorial algorithm for Exact Matching on
bipartite graphs with $n$ vertices on each side. It finds every attainable
red-edge count and one perfect matching for each count in
$2^{O(n^{3/4}\log^{7/4} n)}$ time. On graphs with constant two-sided
vertex expansion the time is $2^{O(\log^4 n)}$, including on
constant-degree regular bipartite expanders.
A failed search for a short augmenting path identifies a set with
few excess neighbors. We delete such sets together with their partners.
Either the deletion history yields a cut in the original graph, or
the remaining graph supports the short paths needed for interpolation.
To fill gaps between consecutive matchings we maintain a table of
subset sums relative to a moving origin. Each reserved cycle enlarges
the table. When no cycle can enlarge it, the remaining short gains
force a stronger congruence or exact equality in each subproblem.
\end{abstract}

\section{Introduction}\label{sec:intro}
A perfect matching in a red-blue bipartite graph may realize only a
few of the integers between its minimum and maximum red counts.
On a single even cycle with alternating colors these two extremes are
the only possibilities. When many cycles interact, a flip can create
new alternating cycles and destroy others. Our approach is to keep
a small collection of disjoint cycles available for later use, and
to learn from the cycles we cannot use to enlarge that collection.

\subsection{Background and related work}
Exact Matching asks for a perfect matching with exactly $k$ red edges.
Papadimitriou and Yannakakis~\cite{PY} posed the problem, and
Mulmuley, Vazirani, and Vazirani~\cite{MVV} gave a randomized parallel
algorithm. The search for a deterministic polynomial-time algorithm
has motivated several structural approaches~\cite{El}. El Maalouly,
Haslebacher, and Wulf~\cite{EHW} gave polynomial-time algorithms for
several dense graph classes, including complete multipartite graphs.
El Maalouly, Haslebacher, Taubner, and Wulf~\cite{EHTW} found the
$\ell$-th smallest distinct perfect-matching weight in $n^{O(\ell)}$
time. In our setting a direct reduced-cost argument suffices near
either extreme. The challenge is to handle all counts far from both.

Goel~\cite{Goel} gives a deterministic $2^{n^{o(1)}}$-time algorithm
on general graphs using permanent lower bounds and polynomial identity
testing. This is asymptotically faster than our bound on unrestricted
bipartite graphs. We give a separate route using bipartite assignment,
graph searches, integer subset sums and enumeration. Expansion gives
a quasipolynomial bound along this route.

A previous manuscript~\cite{SAP} interpolates between perfect
matchings when short augmenting paths exist after prescribed vertex
deletions. Even an expander of degree three can lose all neighbors of
a vertex after only three deletions on the opposite side. We show
how to proceed when a required path fails to exist. We include the
interpolation argument so the proofs here are self-contained.

\subsection{Results}
Let $G=(X,Y,E)$ be a simple bipartite graph with $|X|=|Y|=n$.
Each edge has weight one if red and zero if blue. Write $w(Q)$ for the
sum of the weights in a matching $Q$, and $N_G(A)$ for the neighbors
of a set $A$ on either side. Put $u=u(n)=\ceil{\log_2(n+2)}$.

\begin{definition}[Attainable counts and expansion]
The output consists of the set
$\WL(G)=\{w(Q):Q\text{ is a perfect matching of }G\}$ and one
witness for each member. Write $\WL(G)=\varnothing$ if no perfect
matching exists. We say that $G$ has two-sided vertex expansion at least
$\beta$ if, for every $A$ on either side with $1\le |A|\le n/2$,
\[
                     |N_G(A)|\ge (1+\beta)|A|.
\]
\end{definition}

\begin{theorem}\label{th:main}
For a bipartite graph $G$ as above, all attainable counts and witnesses
can be computed deterministically in time
\[
                    2^{O(n^{3/4}u^{7/4})}
\]
on arbitrary inputs. If $G$ has two-sided vertex expansion at least a
fixed $\beta>0$, the time is $2^{O_\beta(u^4)}$.
\end{theorem}

\begin{corollary}\label{cor:reg}
For fixed $r$ and $\xi>0$, the second bound applies to every $r$-regular
bipartite graph in which each vertex set $S$ of size at most $n$ has
at least $\xi |S|$ boundary edges. This includes cubic bipartite
expanders.
\end{corollary}
\begin{proof}
Let $A$ be a set of $a\le n/2$ vertices on one side. Degree counting
gives $|N_G(A)|\ge a$. Choose $B_0\subseteq N_G(A)$ of size $a$.
The same number of edges leave $A$ for the complement of $B_0$ as
leave $B_0$ for the complement of $A$. Hence
\[
  2\xi a\le|\partial(A\cup B_0)|
       =2e(A,N_G(A)\setminus B_0)\le 2r(|N_G(A)|-a).
\]
This gives $\beta=\xi/r$ on both sides.
\end{proof}

\subsection{Proof outline}
Fix a rational parameter $0<\alpha\le1$. We aim to solve the instance
locally, allowing the procedure to return a set $A$ with
$|N_G(A)|-|A|\le\alpha|A|$ instead. The excess is exactly the number
of vertices in $N_G(A)$ that a perfect matching must match to the
outside. This permits recursion even for a very unbalanced cut
(\secname{sec:outer}).

Locally we work relative to a minimum perfect matching. We reserve
short alternating cycles as long as a new cycle supplies a previously
unavailable difference in a bounded interval. We can shift the origin
of the interval by including the cycle in a reference subset.
If growth stops, every short gain left in the graph is a period of
the table. The greatest common divisor of the periods is itself a
period. Either the table fills the required interval or the remaining
gains satisfy a stronger congruence or all vanish (\secname{sec:reserve}).

Both outcomes need short paths. A failed search identifies vertices
that we remove in matched pairs (\secname{sec:search}). Two counts
govern the argument. A large accumulated deletion history gives a cut
in the input graph, even when the reference matching changes. Within
one stage, few matching edges can cross between the deleted and
surviving vertices. This controls both the growth of the history and
the cost of repairing a maximum matching (\secname{sec:history}).
Sections~\ref{sec:branches} and~\ref{sec:cost} complete the algorithm
and its analysis. \secname{sec:list} gives a separate application to
finding bisections that preserve at least one witness per count.

\section{Recursion on a set with few excess neighbors}\label{sec:outer}
We state the local guarantee first. Its proof occupies
Sections~\ref{sec:reserve}--\ref{sec:cost}. A call to $\loc(G,\alpha)$
may have its own internal recursion. Throughout that call, $G$ and $n$
refer to its input, including when the internal graph has shrunk.

\begin{lemma}[Local alternative]\label{lem:local}
Given $G$ and a rational $0<\alpha\le1$, the procedure $\loc(G,\alpha)$
returns either $\WL(G)$ with witnesses or a set $A$ on one side with
\begin{equation}\label{eq:cut}
   1\le a=|A|\le n/2,\qquad 0\le d=|N_G(A)|-a\le\alpha a .
\end{equation}
Its deterministic running time is $(n+2)^{O(\alpha^{-3}u^3)}$ times
a polynomial in the bit length of $\alpha$.
\end{lemma}

\begin{proof}[Proof of \thm{th:main} assuming \lem{lem:local}]
For expansion at least $\beta$, choose a fixed rational
$\alpha<\min\{1,\beta\}$. The cut in~\eqref{eq:cut} is impossible.
The local bound gives the claimed time. If the expansion constant is
unknown, try $\alpha=1/2,1/4,\ldots$ on the same input until the full
answer is returned. On this class only a constant number of trials is
needed.

\markhead{Splitting the instance.}
In general, solve $n\le1$ directly and set
\begin{equation}\label{eq:alpha}
        \alpha(n)=\frac{1}{\max\{2,\ceil{(n/u^3)^{1/4}}\}} .
\end{equation}
Use this choice at each outer call. If the local procedure solves
the instance, return its output. Otherwise swap the shores if needed
so $A\subseteq X$, and put $B'=N_G(A)$. Every perfect matching uses
exactly $d$ edges from $X\setminus A$ to $B'$. Enumerate their possible
matchings $J$ in at most $(n+2)^{2d}$ trials. If $C\subseteq X$ and
$D\subseteq Y$ are the endpoints of $J$, solve the induced graphs
\[
      G_1=G[A,B'\setminus D],\qquad
      G_2=G[X\setminus(A\cup C),Y\setminus B']
\]
recursively. The notation $G[U,V]$ takes the indicated left and right
sets. The answer is the union over $J$ of
$w(J)+\WL(G_1)+\WL(G_2)$, with set addition. Indeed, no edge joins
$A$ to $Y\setminus B'$, and $J$ accounts for all edges in the other
direction. Conversely any pair of child witnesses combines with $J$.
Computing all weights together avoids branching on the target weights
of the children.

\markhead{Total branching.}
The two sizes are $a$ and $n-a-d$. Both are positive since
$\alpha\le1/2$, and either size $n'$ is at most $n-a$. By concavity,
\begin{equation}\label{eq:tel}
 d\le a n^{-1/4}u^{3/4}
   \le \tfrac43 u^{3/4}\big(n^{3/4}-(n')^{3/4}\big).
\end{equation}
Let $n_0$ be the initial size, $u_0=u(n_0)$ and
$C(s)=(n_0+2)^{(8/3)u_0^{3/4}s^{3/4}}$.
Then $(n+2)^{2d}C(n')\le C(n)$. The number of outer calls in
a subtree of size $n$ is at most $(2n-1)C(n)$ by induction. Indeed
the two child coefficients sum to $2n-2d-2$, leaving room for the
current call, including when $d=0$.

The work at each node is additive. Local work takes
$2^{O(\alpha^{-3}u^4)}$ time. Substituting~\eqref{eq:alpha} gives
$\alpha^{-3}u^4=O(u^4+n^{3/4}u^{7/4})=O(n^{3/4}u^{7/4})$.
Enumerating edge sets and merging witnesses also fits this bound,
since $d\le n^{3/4}u^{3/4}$. Multiplying by the node bound proves
the result.
\end{proof}

\section{Reserving cycles with a moving origin}\label{sec:reserve}
We turn to the local procedure. A stage receives a balanced induced
subgraph $H$ of $G$ and an integer $g\ge1$. It has the invariant
\begin{equation}\label{eq:inv}
             m-m'\in g\mathbb Z\quad(m,m'\in\WL(H)).
\end{equation}
Initially $(H,g)=(G,1)$. A stage returns the empty set if $H$ has
no perfect matching. On the empty graph it returns zero with the
empty witness. Otherwise fix a minimum-weight perfect matching $M$
of $H$ and regard it as a bijection from left to right. A set of
pairs refers to matched pairs of this $M$ within the stage.

\subsection{Short gains}
Contract the pairs and use their left vertices as labels.
The directed graph $D_M(H)$ has one arc $i\to j$ for every edge
$(i,M(j))$, including a loop for every pair. Give it gain
\[
                \gamma(i,j)=w(i,M(j))-w(i,M(i)).
\]
The gain of a walk is the sum of its arc gains with multiplicity.
On a simple directed cycle, reassign each left vertex to the right
partner of its successor. The change in weight is the cycle gain.
By minimality of $M$ and~\eqref{eq:inv}, every such gain is a
nonnegative multiple of $g$. For an integer $L\ge g$, a short cycle
is a simple directed cycle of length at most $L$. Its gain is at
most $L$. We will reserve vertex-disjoint short cycles of positive
gain and use their subset sums as increments of $w(M)$.

\subsection{A period lemma}
Write $I=[-L,L]\cap\mathbb Z$. For $W\subseteq I$ call
$a\in\{0,\ldots,L\}$ a period if
\[
         x\in W\quad\Longleftrightarrow\quad x+a\in W
                 \qquad(x,x+a\in I).
\]
The gcd assertion is a special case of the Fine--Wilf theorem~\cite{FW} for the indicator of $W$.
Here is a direct proof.
\begin{lemma}[Periods on a bounded interval]\label{lem:period}
If $a,b$ are periods with $a\ge b$, then $a-b$ is a period.
Consequently the gcd of any nonempty set of positive periods is a
period. If $0\in W$, every multiple of this gcd in $I$ belongs to $W$.
\end{lemma}
\begin{proof}
Suppose $x,x+a-b\in I$. If $x+a\le L$, compare membership along
$x,x+a,x+a-b$. Otherwise $x>0$ since $a\le L$, so $x-b\ge-L$.
Compare along $x,x-b,x+a-b$. In both cases membership is unchanged.
Subtractive Euclid gives the gcd assertion. Starting at zero and taking
steps of the gcd in either direction proves the last assertion.
\end{proof}

\subsection{Building the table}
Let $P$ be the set of labels on the cycles reserved so far. Maintain
a nonnegative integer $z$ and a set $0\in W\subseteq I\cap g\mathbb Z$.
For each $x\in W$ we store a subset of the reserved cycles of total
gain $z+x$. Initially $P=\varnothing$, $z=0$, $W=\{0\}$. Stop with a
full table as soon as $[0,L]\cap g\mathbb Z\subseteq W$.

Otherwise look for a short cycle outside $P$ whose gain $a>0$ is
not a period of $W$. Reserve it and perform one of the following
updates that strictly enlarges $W$.
\begin{equation}\label{eq:shift}
\begin{aligned}
 (+)\quad & W\gets W\cup((W+a)\cap I), && z\gets z,\\
 (-)\quad & W\gets W\cup((W-a)\cap I), && z\gets z+a .
\end{aligned}
\end{equation}
If neither update works, membership agrees at every pair of positions
at distance $a$, contrary to the choice of the cycle.
In $(+)$ use the new cycle only for the new entries.
In $(-)$ include it in the witnesses of all old entries. For a new
entry $x-a$, use the old witness for $x$ unchanged, since
$(z+a)+(x-a)=z+x$. Thus even negative table positions are witnessed
by ordinary subsets. We need not store all attainable sums.

\begin{lemma}[Cycle reservation]\label{lem:pack}
The construction reserves at most $2\floor{L/g}$ cycles and
$|P|\le B/g$ pairs, where $B=2L^2$. It gives one of the following outcomes.
\begin{enumerate}
\item The table represents every multiple of $g$ from $z$ through
$z+L$, with $0\le z\le |P|$ and $g\mid z$.
\item Every short cycle outside $P$ has gain zero.
\item Some $g'\in[2g,L]\cap g\mathbb Z$ divides the gain of every short cycle outside $P$.
\end{enumerate}
The last two conclusions persist under subsequent pair deletions.
\end{lemma}
\begin{proof}
Each reservation adds a position to a table of size at most
$2\floor{L/g}+1$. Each cycle uses at most $L$ pairs, and the gain
of any reserved subset is at most $|P|$, in particular for the witness
of position zero. If the table remains incomplete, let $D$ be the set
of positive short gains outside $P$. If $D$ is empty the second
conclusion holds. Otherwise every member of $D$ is a period, and
$g'=\gcd D$ is a multiple of $g$. Equality would fill the table by
\lem{lem:period}. This proves the third conclusion. Deleting whole
pairs creates no new cycles relative to the fixed matching.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.535cm,y=.54cm,font=\small]
 \node[ink] at (-4.8,0) {Gain};
 \node[ink] at (-2.0,0) {Update};
 \node[ink] at (14,0) {$z$};
 \fill[sea!8] (5.55,-5.43) rectangle (12.45,-.57);
 \foreach \i in {0,...,12} {
  \pgfmathtruncatemacro{\distval}{\i-6}
  \node[ink] at (\i,0) {\scriptsize$\distval$};
  \foreach \r in {1,...,5}
   \draw[ink!20,fill=white] (\i,-\r) circle[radius=1.3pt];
 }
 \draw[ink!45] (-6.05,-.47)--(14.7,-.47);
 \foreach \r/\a/\sign/\base in {1/{-}/{-}/0,2/1/{+}/0,3/4/{+}/0,4/4/{-}/4,5/6/{+}/4} {
   \node at (-4.8,-\r) {$\a$}; \node at (-2.0,-\r) {$\sign$};
   \node at (14,-\r) {$\base$};
 }
 \foreach \r/\i in {1/6,2/6,3/6,3/7,4/6,4/7,4/10,4/11,5/2,5/3,5/6,5/7,5/10,5/11}
    \fill[ink] (\i,-\r) circle[radius=2.6pt];
 \foreach \r/\i in {2/7,3/10,3/11,4/2,4/3,5/8,5/9,5/12}
    \fill[rust] (\i,-\r) +(-.19,0)--+(0,.19)--+(.19,0)--+(0,-.19)--cycle;
\end{tikzpicture}
\caption{A table with $L=6$ and $g=1$. Diamonds mark new positions.
The second gain of four cannot enlarge the table by a positive shift.
Moving the origin to four creates positions $-4$ and $-3$. The last
shift uses these to fill positions 2 and 3. The shaded part of the last
row represents all gains from 4 to 10.}\label{fig:window}
\end{figure}

\figref{fig:window} illustrates why both signs matter.
The reservation step is deterministic. Enumerate simple directed
cycles by their vertex sequences, choose the first one that permits
an update and prefer $(+)$ when both signs work. Use fixed label
orders to resolve all other choices as well.

\section{Searching for short paths}\label{sec:search}
For the rest of a local call, set
\begin{equation}\label{eq:params}
\begin{gathered}
  \delta=\alpha/128,\qquad b=\min\{i\ge1:(1+\delta)^i>n\},
       \qquad L=4b+2,\\
  B=2L^2,\qquad \Emax=4B,\qquad
  T=\ceil{64\Emax/\alpha},\qquad h=1+\floor{\log_2 L}.
\end{gathered}
\end{equation}
Start by testing for a perfect matching of $G$. If none exists,
return the empty set. Handle $n\le1$ directly. For $T>n/8$, enumerate
all permutations. We justify this cost in \secname{sec:cost}.
Henceforth $T\le n/8$.

After reserving $P$, let $K$ be the graph induced by the remaining
pairs. Its size per side is $N$. The restriction of $M$ is perfect
on $K$. Whenever a search below fails, it gives a set $U$ on one
side with
\begin{equation}\label{eq:batch}
           1\le |U|\le N/2,\qquad |N_K(U)|\le(1+\delta)|U|.
\end{equation}
Delete $U$ and its partners under $M$ and record the batch as left
or right according to the side of $U$. At most $\delta |U|$ different
neighbors of $U$ survive this deletion. Recompute the requested
objects on the smaller $K$ using the same $M$. If the cumulative
count reaches $T$, use \secname{sec:history} to stop the entire local
call with a cut. The empty $K$ passes the diameter test vacuously and
needs no augmentation.

\begin{lemma}[Two search certificates]\label{lem:bfs}
Each of the following tasks takes polynomial time and either succeeds
or returns a set satisfying~\eqref{eq:batch}.
\begin{enumerate}
\item Verify that every ordered pair in $D_M(K)$ is joined by a
directed path of length at most $2b$.
\item For a given nonperfect matching $Q$ of $K$, find a
$Q$-augmenting path of length at most $4b+1$.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first task use breadth-first searches. For a pair at distance
greater than $2b$, possibly infinite, the forward ball of radius $b$
from the source and the reverse ball of radius $b$ from the destination
are disjoint. One has size at most $N/2$. A forward step takes the
neighborhood on the left and maps back by $M^{-1}$. A reverse step
does the same on the right using $M$. The loops make the sets nested.
Growth by a factor greater than $1+\delta$ at every step would give
more than $n$ labels. A step with smaller or equal growth on the
smaller side supplies~\eqref{eq:batch}.

For the second task direct edges outside $Q$ from left to right and
edges in $Q$ from right to left. Let $S_i$ be the left vertices
reachable from free left vertices within $2i$ steps, and $R_i$ the
right vertices that can reach free right vertices within $2i$ steps.
If no short augmenting path exists, there is no edge between $S_b$
and $R_b$. An edge outside $Q$ would join the two searches. For an
edge $(x,y)\in Q$ between them, the path reaching $x$ must end in
$y\to x$, so the searches could meet at $y$. In either case, erasing
repetitions gives the required augmenting path.

The perfect matching $M|_K$ now implies $|S_b|+|R_b|\le N$.
For $i<b$ every neighbor of $S_i$ is matched by $Q$, and its partner
is in $S_{i+1}$. If the edge witnessing adjacency belongs to $Q$,
that partner already belongs to $S_i$. Thus
\[
       |S_{i+1}|\ge |N_K(S_i)|,\qquad
       |R_{i+1}|\ge |N_K(R_i)|.
\]
Both initial sets are nonempty. The same growth argument applied
on the smaller side proves the claim.
\end{proof}

\section{Counting deletions}\label{sec:history}
There are two scales in the analysis. Within a stage we count edges
that cross from its deleted pairs to its surviving pairs. Along a
branch of the local recursion we count vertices from all stages to
extract a cut in $G$.

\subsection{One stage}
Let $\sL$ and $\sR$ denote the sets of pairs deleted in left and
right batches of~\eqref{eq:batch} in this stage only. Write
\[
    O=P\cup\sL\cup\sR,\qquad s=|\sL|+|\sR|,\qquad t=|O|=|P|+s.
\]
Here and below, $|O|$ counts pairs. Write $K$ also for the set of
pairs still present. Consider a matching $J$ of $H$ that covers
both endpoints of every pair of $O$ and has no edge internal to $K$.
Every perfect matching of $H$ restricts to such a $J$ on the edges
touching $O$. As $O$ is balanced, the two crossing counts are
equal. Denote their common value by $c$.

\begin{lemma}[Crossing count]\label{lem:cross}
For every such $J$,
\begin{equation}\label{eq:c}
                         c\le |P|+\delta s .
\end{equation}
\end{lemma}
\begin{proof}
Let $[U,V]$ count edges of $J$ from the left of $U$ to the right
of $V$. Equating the two totals incident to $\sR$ and cancelling
its internal edges gives
\[
 [\sR,K]\le[P,\sR]+[\sL,\sR]+[K,\sR].
\]
We have dropped the nonnegative term $[\sR,P]+[\sR,\sL]$ from the
left side. Hence
\begin{align*}
 c&=[P,K]+[\sL,K]+[\sR,K]\\
  &\le |P|+[\sL,K]+[\sL,\sR]+[K,\sR].
\end{align*}
Charge each edge in the last three terms to the batch that first
removed one of its endpoints. In $[\sL,\sR]$ either endpoint may
come first. In all cases the deleted endpoint was on the side
used to certify~\eqref{eq:batch}, and the opposite endpoint survived
that batch. The latter endpoints are distinct because $J$ is a
matching. A batch of size $v$ thus receives at most $\delta v$
charges. Summing proves~\eqref{eq:c}.
\end{proof}

\subsection{History along a branch}
Each recursive call inside $\loc$ will be made on $H-V(J)$ with a
modulus at least twice the previous one and at most $L$. Thus there
are at most $h$ stages. Record, in order, the removal of $P$, the
left and right batches, and the endpoints of $J$ in $K$. The first
and last removals are called exceptional. All removals have equally
many vertices on each side. The last one removes $c$ vertices per
side even if they are not partners under $M$.

Let $S$ be the cumulative number removed per side in left and right
batches, and $Z$ the corresponding exceptional count. These variables
are local to the branch, initialized to zero. By \lem{lem:cross} the
exceptional increase in one stage is at most $2|P|+\delta s$.
Since $g$ starts at one and at least doubles,
\begin{equation}\label{eq:sumP}
       \sum_j|P_j|\le
       B\sum_{j\ge0}2^{-j}=2B,\qquad
       Z\le 4B+\delta S=\Emax+\delta S .
\end{equation}
These inequalities also hold partway through a stage. Only the
current $s$ appears in the increase. Charging the cumulative $S$
each time would count earlier batches repeatedly.

\begin{lemma}[Extracting a cut]\label{lem:cut}
When $S$ first reaches or exceeds $T$, the deletion history yields
a set satisfying~\eqref{eq:cut} in the graph $G$ in polynomial time.
\end{lemma}
\begin{proof}
The last batch has size at most $n/2$. Thus
$T\le S\le T+n/2\le5n/8$.
Write $x,y$ for the total sizes of the left and right batches, with
$x+y=S$. By symmetry suppose $x\ge y$. Take the $x$ left vertices
removed in left batches. Discard a vertex if it is adjacent in $G$
to a right vertex removed in a right batch \emph{earlier} than
itself. At the earlier deletion the discarded vertex was still
present. Each intermediate graph is induced on the surviving vertices,
so at most $\delta y$ vertices are discarded. The remaining set $A$
has size
\[
              a\ge x-\delta y\ge (1-\delta)S/2 .
\]
Its neighbors in $G$ include at most $x$ right vertices from left
batches and at most $Z$ exceptional vertices. Every other neighbor
was still present immediately after the left batch removing the
vertex witnessing adjacency. There are at most $\delta x$ such
neighbors in total. Since $G$ has a perfect matching,
\begin{align}
 0\le d=|N_G(A)|-a
 &\le x+Z+\delta x-a\le Z+\delta S\nonumber\\
 &\le \Emax+2\delta S\le\alpha S/32 .\label{eq:excess}
\end{align}
This suffices if $a\le n/2$. Otherwise take $A'=Y\setminus N_G(A)$.
Since $a\le S\le5n/8$, we have $n/4\le n-a-d=|A'|<n/2$.
As $N_G(A')\subseteq X\setminus A$, its excess is at most
$n-a-|A'|=d\le\alpha|A'|$ and again is nonnegative.
\end{proof}

This cut refers to $G$, independently of the matchings chosen along
the branch. We therefore abandon the entire local computation as soon
as any branch returns a cut. All partial weight lists can be discarded.

\section{Completing a local call}\label{sec:branches}
After the initial tests in \secname{sec:search}, call $\run(G,1)$ with
empty history. \algref{alg:stage} gives the control flow. Failure of a
search in one stage restarts only the work on $K$ in that stage.
A cut terminates the local call and starts the outer recursion.

\begin{figure}[tbp]
\refstepcounter{algorithm}\label{alg:stage}
\hrule\smallskip
\noindent\heading{Algorithm \thealgorithm}\quad $\run(H,g)$ with a branch-local deletion history\par
\smallskip\hrule\smallskip
\small\noindent
\lnum{1}Return the trivial answer if $H$ is empty or has no perfect matching.\\
\lnum{2}Find a minimum-weight perfect matching $M$ of $H$.\\
\lnum{3}Apply \lem{lem:pack}. Record $P$ as exceptional and initialize $K=H-P$.\\
\lnum{4}\op{repeat}\\
\lnum{5}\quad If the table is full, attempt the repaired sequence of \secname{sec:repair}.\\
\lnum{6}\quad Otherwise test the directed diameter of $K$ relative to $M$.\\
\lnum{7}\quad On success leave the loop, retaining the result.\\
\lnum{8}\quad Delete the certified batch and its $M$-partners from $K$. Update $S$.\\
\lnum{9}\quad If $S\ge T$, terminate $\loc$ with the cut of \lem{lem:cut}.\\
\lnum{10}If the table is full, return the union of the middle and endpoint answers.\\
\lnum{11}Initialize the output to the empty set.\\
\lnum{12}\op{for each} matching $J$ covering $O=H-K$ as in \lem{lem:cross} \op{do}\\
\lnum{13}\quad For zero short gains find any perfect matching of $H-V(J)$, if one exists.\\
\lnum{14}\quad Otherwise call $\run(H-V(J),g')$ with the additional exceptional endpoints.\\
\lnum{15}\quad Extend each resulting witness by $J$ and record its weight and witness.\\
\lnum{16}Return the output, keeping one witness per weight.\par
\smallskip\hrule
\end{figure}

\subsection{Passing to a stronger congruence}\label{sec:cong}
Suppose the table is incomplete. Use the successful diameter test on
$K$ after any deletions. Work modulo $g'$ in the third case of
\lem{lem:pack}. In the zero-gain case read all congruences as
equalities of integers. Every closed directed walk of length at most
$L$ in $D_M(K)$ has gain congruent to zero, since its arc occurrences
can be partitioned into simple directed cycles of length at most $L$.

For nonempty $K$ choose a root $r$ and paths from $r$ to every
$i$ and from every $i$ back to $r$, each of length at most $2b$.
Let $\phi_i$ be the gain of the chosen path from $r$ to $i$.
For an arc $i\to j$ compare two closed walks. One goes from $r$
to $i$, traverses the arc, then goes from $j$ back to $r$.
The second uses the chosen path from $r$ to $j$ and the same return
path. Both lengths are at most $4b+1\le L$. Subtracting gives
\begin{equation}\label{eq:potential}
               w(i,M(j))\equiv w(i,M(i))-\phi_i+\phi_j .
\end{equation}
Thus \emph{any} two matchings in $K$ covering the same left and
right endpoint sets have congruent weights. Summing the right side
uses a fixed contribution for each endpoint separately. This also
holds for empty $K$.

Enumerate $J$ by repeatedly choosing the first uncovered vertex
of $O$ and trying each unused neighbor. For each $J$ let
$H'=H-V(J)$. The vertices of $H'$ lie in $K$ and need not be
unions of $M$-pairs. Equation~\eqref{eq:potential} is exactly what
allows the next stage to forget $M$. For zero gains all completions
of $J$ have the same weight, so one ordinary matching computation
suffices. Otherwise append the $c$ additional endpoints per side in
$K$ to a copy of the exceptional history, recurse with $g'$, and
add $w(J)$ to each returned value. Every perfect matching of $H$
induces one of the enumerated $J$, and every returned completion
extends by $J$.

\subsection{Repairing the maximum and interpolating}\label{sec:repair}
Suppose the table is full. Let $m_-=w(M)$ and take a maximum-weight
perfect matching $M^+$ of $H$ of weight $m_+$. We keep $M^+$ fixed
during this stage. The following two operations use the augmentation
search of \lem{lem:bfs}. If a search fails, delete the certified
batch using partners under $M$.
Unless a cut is returned, repeat both operations from the beginning
on the smaller $K$.

\begin{lemma}[Cost of repairing the restriction]\label{lem:repair}
Upon success, the first operation constructs a perfect matching $Q^+$
of $K$ satisfying
\begin{align}
   m_+-w(Q^+)&\le t+(2b+1)c \nonumber\\
     &\le (2b+2)|P|+\big(1+(2b+1)\delta\big)s .\label{eq:repair}
\end{align}
Here $c$ is the crossing count of $M^+$ at $O$.
\end{lemma}
\begin{proof}
Take as $J$ precisely the edges of $M^+$ touching $O$.
There are $t-c$ internal edges and $c$ edges crossing each way.
Restriction to $K$ therefore loses at most $t+c$ red edges and
leaves exactly $c$ free vertices on each side. Augment until perfect.
Each path has length at most $4b+1$, so it removes at most $2b$
matched edges. Adding the losses yields the first inequality.
Substitute $t=|P|+s$ and $c\le |P|+\delta s$ from
\lem{lem:cross} for the second.
\end{proof}

Only the $c$ crossing pairs require repairs. Bounding them by the
total $t$ of deleted pairs would introduce an extra factor of order
$1/\alpha$ in the local bound.

\begin{lemma}[Interpolation]\label{lem:sweep}
Upon success, the second operation produces a sequence of perfect
matchings of $K$ from $M|_K$ to $Q^+$ in which consecutive weights
differ by at most $L$.
\end{lemma}
\begin{proof}
Use the sweep of~\cite[Lemma 2.2]{SAP}. Process the alternating
cycles of $M|_K\triangle Q^+$ one at a time. On a cycle write the
current edges as $(x_i,y_i)$ and the new ones as $(x_i,y_{i+1})$
with indices taken cyclically. Delete $(x_1,y_1)$. For $i=1,\ldots,k-1$
on a cycle of $k$ pairs, replace $(x_{i+1},y_{i+1})$ by $(x_i,y_{i+1})$
in one step. Finally add $(x_k,y_1)$. Consecutive states add and
delete at most one edge each, and each state lacks at most one pair.

Independently augment every nonperfect state by a short path.
Continue the original sweep from the unaugmented state.
For consecutive repaired matchings, the number of edges in either
one but not the other is at most $(2b+1)+1+2b=L$ in each direction.
These terms count an insertion by one repair, an elementary change,
and a deletion by the other repair. As both matchings have the same
size and the weights are binary, the weight difference is at most $L$.
\end{proof}

\subsection{Filling the middle and finding the endpoints}\label{sec:middle}
Extend each matching of \lem{lem:sweep} by $M$ on $O$.
Call the resulting weights $v_0,\ldots,v_q$, so that $v_0=m_-$.
The last is at least $m_+-F$, where we set
\begin{equation}\label{eq:F}
        F=(2b+2)B+\ceil{\big(1+(2b+1)\delta\big)T}.
\end{equation}
Indeed $s\le S<T$ and \lem{lem:repair} applies. All reserved cycles
still have their original $M$ edges in each extension. From $v_i$
we can therefore realize the full set
\begin{equation}\label{eq:lattice}
      [v_i+z,v_i+z+L]\ \cap\ (m_-+g\mathbb Z).
\end{equation}
Here $z$ is the final origin in \lem{lem:pack}. Subtract $v_i+z$
from a requested value and flip the cycles stored at that position.
All left endpoints are congruent to $m_-$ since $g\mid z$ and
\eqref{eq:inv} holds. Successive intervals share the larger of their
left endpoints by \lem{lem:sweep}. The weights need not be monotone.
Since $z\le B\le F$, any still missing attainable weight lies within
$F$ of one of the two extremes. This remains true for empty $K$,
whose sequence consists of the empty matching.

For the lower endpoint use all of $H$. In $D_M(H)$ with lengths
$\gamma$ there is no negative cycle. Compute distances $\pi_i$
from a new source with zero-length arcs to all labels. Put
\[
            \rho(i,M(j))=\gamma(i,j)+\pi_i-\pi_j\ge0
\]
These integral costs sum to $w(Q)-m_-$ on every perfect matching
$Q$ of $H$. Thus each solution within $F$ of $m_-$ uses at most $F$
positive-cost edges. Enumerate matchings of such edges with total
cost at most $F$, including the empty choice, and complete each
using only zero-cost edges if possible. One completion suffices
for each choice. Apply the same method with colors interchanged to
cover the upper endpoint.

\section{Correctness and cost of the local procedure}\label{sec:cost}
\begin{proof}[Proof of \lem{lem:local}]
Each failed search removes at least one pair. At every recursive
transition \eqref{eq:potential} gives the invariant for the next
stage with modulus $g'\ge2g$. No stage has modulus above $L$.
All intermediate graphs are induced, and adjacent stages may use
different reference matchings. These facts justify the history
assumptions of \secname{sec:history}. A cut returned by any stage
is valid in $G$ by \lem{lem:cut}. If no cut is returned, induction
on the remaining depth proves completeness and soundness. The
congruence branch enumerates every possible restriction $J$ and
extends each completion. The interpolation branch covers every attainable
weight by~\eqref{eq:lattice} and the two endpoint searches. All
operations keep actual witnesses.

\markhead{Local costs.}
We have $b=O(u/\alpha)$, $L=O(u/\alpha)$ and
$T=O(L^2/\alpha)$. In particular $(2b+1)\delta=O(u)$.
It follows from~\eqref{eq:F} that
\begin{equation}\label{eq:localtime}
                 F=O(L^3+uT)=O(\alpha^{-3}u^3).
\end{equation}
The base case $T>n/8$ costs at most $(n+2)^{O(T)}$.
Otherwise the reservation takes $(n+2)^{O(L)}$ time per stage,
including at most $2L$ successful table updates and one final scan.
Each attempt at the two searches or the sweep requires polynomially
many operations, and there are at most $n$ restarts per stage.
Endpoint enumeration takes $(n+2)^{O(F)}$ time. Assignment, shortest
paths and witness reconstruction have polynomial bit cost per trial.
All parameters can be computed by integer comparisons. When computing
$b$ by rational powers, stop early if $4i\ge n$ is reached, since the
base case is then certain. Thus even a very small input $\alpha$ does
not require storing numbers with exponentially many bits.

\markhead{Number of stages visited.}
A stage that enumerates $J$ has at most $(n+2)^{2t}$ trials,
as at most $2t$ vertices of $O$ must be covered. On one branch sum
$t$ only at stages performing this enumeration. Equation~\eqref{eq:sumP}
and the stopping rule give
\[
                    \sum_j t_j=\sum_j(|P_j|+s_j)\le 2B+T.
\]
In any rooted tree the number of leaves is at most the largest
product of branching factors on a root-to-leaf path. This follows
by descending each time to a child with the largest number of leaves.
Count unsuccessful trials as leaves. There are at most
$(n+2)^{2(2B+T)}$ leaves, and multiplying by $h+1$ bounds the
number of nodes. The same bound holds for a computation interrupted
by a cut. Since $B+T=O(F)$, all local work fits the claimed time.
\end{proof}

\subsection{Where the exponent comes from}\label{sec:account}
The two savings in the proof are independent. To see this, suppress
logarithmic factors and write $B=O(L^p)$. The bound $p=3$ would
follow from reserving up to $L$ cycles of each of $L$ possible gains,
each of length at most $L$. In that simpler construction, keep even
the incomplete groups. Every short positive gain outside the
reservation has a full group. If no group is full, all remaining
short gains vanish. If the gcd of full-group gains exceeds $g$, use
that gcd in the congruence branch.

When their gcd is $g$, let $d$ be their largest gain and put
$z=d(d-1)$. Modulo $d$ the gains generate exactly the multiples of
$g$. Each residue has a shortest additive representation of at most
$d/g-1$ terms since its partial sums are distinct modulo $d$. This
representation uses no $d$ and sums to at most $z$. To reach a
given multiple of $g$ in $[z,z+L]$, take the representation for its
residue and add at most $d-1+\floor{L/d}\le L$ copies of $d$.
This is the residue argument of~\cite[Lemma 2.4]{SAP}.

With a bound of $t$ on the number of repairs, the endpoint radius
would be $O(LT)$, of order $\alpha^{-(p+2)}$ up to logarithms.
Counting actual crossings in \lem{lem:repair} changes this to
$\alpha^{-(p+1)}$. Balancing against the outer contribution $\alpha n$
gives powers $5/6$ and $4/5$ for $p=3$, respectively. The moving
origin gives $p=2$, hence $3/4$ with crossing counts. Summing
reservations geometrically and charging each batch once removes the
need to multiply the exponent by the recursion depth.

\section{A list of bisections for all target counts}\label{sec:list}
A question in~\cite[Section 9]{Packing} asks for a list of hierarchies
that preserves at least one witness throughout a whole hierarchy.
Here we consider a single split and permit the witness to depend
on the requested count.
Fix a reference perfect matching $M_0:X\to Y$ of $G$. In this section
a bisection is a set $U\subseteq X$ of size $\floor{n/2}$, with
corresponding right side $M_0(U)$. For a perfect matching $Q$, define
\[
                      q_U(Q)=|Q(U)\setminus M_0(U)|.
\]
After computing witnesses for all counts, one could order the cycles
of $M_0^{-1}Q$ for each witness and take a prefix to get $q_U(Q)\le1$.
We give an alternative that visits only one child per guess at each
split. It needs no weight information from the other child.

\begin{proposition}\label{prop:list}
One can list at most $(n+2)^{O(n^{3/4})}$ bisections in deterministic
time $2^{O(n^{3/4}u^4)}$ so that for every $k\in\WL(G)$ some listed
$U$ and some witness $Q$ of weight $k$ satisfy
\begin{equation}\label{eq:q}
                          q_U(Q)\le 1+\tfrac43 n^{3/4}.
\end{equation}
Alternatively, in time $2^{O(n^{3/4}u^{7/4})}$ the list size is at
most $(n+2)^{O(n^{3/4}u^{3/4})}$ and the bound on $q_U(Q)$ is
$1+\tfrac43 n^{3/4}u^{3/4}$.
\end{proposition}
\begin{proof}
Order blocks of equal left and right sizes and select the first
$\floor{n/2}$ left vertices. Initially there is just one block.
Refine only the block containing the prefix boundary. For a current
block of size $m$ run the local procedure with
$\alpha=1/\max\{2,\ceil{m^{1/4}}\}$ for the first claim, or with
\eqref{eq:alpha} at size $m$ for the second.

If a cut is returned, guess the two endpoint sets $C,D$ of the $d$
crossing edges as in \secname{sec:outer}. The pairing itself can be
left unspecified. Replace this block by three blocks. Put the two
ordinary children first, in the order for which no edge goes from
the earlier left side to the later right side. This is $G_1,G_2$
for a cut found on the left and the reverse order for a cut on the
right, with the original shores restored. Put the exceptional block
$(C,D)$ last among the three. See \figref{fig:matrix}. Apart from
exceptional blocks, no edge goes forward between distinct blocks,
as can be seen at the split that first separated them.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.96cm,y=.59cm,font=\small]
 \fill[sea!12] (0,1) rectangle (3,3);
 \fill[sea!12] (3,-1) rectangle (6,1);
 \fill[ink!6] (0,-1) rectangle (3,1);
 \fill[rust!11] (0,-2.15) rectangle (7.35,-1);
 \fill[rust!11] (6,-2.15) rectangle (7.35,3);
 \draw[ink!60] (0,-2.15) rectangle (7.35,3)
 (3,-2.15)--(3,3) (6,-2.15)--(6,3) (0,-1)--(7.35,-1) (0,1)--(7.35,1);
 \node at (1.5,3.65) {$B'\setminus D$};
 \node at (4.5,3.65) {$Y\setminus B'$};
 \node at (6.675,3.65) {$D$};
 \node[left] at (0,2) {$A$};
 \node[left] at (0,0) {$X\setminus(A\cup C)$};
 \node[left] at (0,-1.58) {$C$};
 \node[sea] at (1.5,2) {$G_1$};
 \node[sea] at (4.5,0) {$G_2$};
 \node[ink] at (4.5,2) {\large $0$};
 \node[ink] at (1.5,0) {$*$};
 \node[rust] at (6.675,-1.58) {$J$};
\end{tikzpicture}
\caption{One left-side cut in the bipartite adjacency matrix.
The top middle block is zero because $B'=N_G(A)$. The block
marked $*$ is unrestricted. A consistent witness uses $J$ in the
exceptional block. The reference matching need not use it.}\label{fig:matrix}
\end{figure}

If the boundary falls between blocks, finish. Inside an exceptional
block take any required number of left vertices and finish. Inside
an ordinary block continue refining it. If the local procedure solves
the boundary block, try one witness $Q_*$ of each returned weight.
Extend the edges of $M_0$ internal to that block to an arbitrary
bijection $f$ of its two sides. The added pairs need not be edges.
List the cycles of $f^{-1}Q_*$ in succession, each in cyclic order.
For the required prefix $V$, at most one cycle is cut, giving
$|f(V)\setminus Q_*(V)|\le1$.

For any attainable $k$, fix a witness and follow its endpoint choices.
All blocks are then internally matched by that witness. In the final
ordinary block, if present, substitute the returned witness of the
same weight. Write $Q$ for the result. Let $D_*$ be the total size per
side of all exceptional blocks, and $j$ the number of selected exceptional
left vertices. In $M_0(U)\setminus Q(U)$, at most $j$ images come
from those left vertices. At most $D_*-j$ more land on exceptional
right vertices, since $Q(U)$ contains $j$ of them. By the order of
the ordinary blocks, the only possible remaining loss occurs within
the final partially selected block. Its contribution is at most one
by the choice of $f$. The two differences of the images have equal
cardinality, so $q_U(Q)\le D_*+1$.

In the first setting sum~\eqref{eq:tel} without the factor $u^{3/4}$.
This gives $D_*\le(4/3)n^{3/4}$. In the second setting keep the
factor. There are at most $(n+2)^{2d}$ endpoint guesses at a split.
Only one child is visited per guess, and the terminal step contributes
at most $n+1$ choices. The same product bound as in \secname{sec:cost}
gives the list sizes. The depth is at most $n+1$, and \lem{lem:local}
gives the two time bounds.
\end{proof}

\section{Discussion}
The algorithm may compute the whole weight set at the root, including
on an expander. Thus the list construction need not be faster than
solving the instance. Its useful feature is the absence of a target
allocation at splits. It remains open whether one can directly
construct a small list with polylogarithmic crossing count in
quasipolynomial time for all bipartite inputs.

Within the local procedure, a source of cost is reserving up to
$2L$ cycles of length up to $L$. When every available cycle has gain
one, representing an interval of width $L$ by independently flipping
cycles really does require $L$ cycles. A stronger bound might exploit
the relation between the lengths of these cycles and the actual
weight changes in the sweep. Our proof bounds these two quantities
separately.

\section*{Use of AI}
\mbox{ChatGPT 6.3 Astra(max)} was used to develop the algorithm and
proofs, including the moving-origin construction, to prepare the
manuscript, and to produce the Python and Lean files.
\mbox{Gemini Neon(high)} suggested studying constant-degree expanders
through short augmenting paths and reviewed a preliminary research
note. In particular, it suggested applying \lem{lem:cross} also to
the maximum-weight perfect matching, giving the repair bound in \lem{lem:repair}
and the intermediate $4/5$ exponent in \secname{sec:account}.
The moving-origin argument and the final bounds were developed
after that review.

\appendix
\section{Implementation and verification}\label{sec:checks}
The accompanying reference implementation \texttt{sparse\_em.py}
uses integer arithmetic and rational comparisons. We enumerate
cycles in increasing order of gain, breaking ties by length and
labels. The two endpoint radii may be reduced to the distances
actually left uncovered by the middle interval. The thresholds in
the proof are large. On all small instances below, the default solver
either rejects an infeasible input or reaches the direct base case.
We therefore exercise the internal algorithm separately, with explicitly
modified parameters.

\markhead{Finite comparisons.}
An independent backtracking enumeration gives the true set of counts.
We compare this set with the computed set and check the vertex coverage,
edges and weight of every returned witness. For each listed parameter
choice in \prop{prop:list} and each attainable count, we check the
existence of a witness meeting the path bound $1+\sum d$ for at least
one generated bisection. The table tests verify the period implication
for every Boolean word containing the origin through $L=9$, and check
the actual subset witnesses for every growing update sequence, including
both signs, through $L=4$.

\begin{center}
\small
\begin{tabular}{@{}lr@{}}
\toprule
Test family & Cases\\
\midrule
All absent, blue or red choices on $0$ to $3$ pairs & 19,768\\
Seeded graphs on $4$ to $8$ pairs & 500\\
Constructed inputs for specific branches & 7\\
Boolean words on $[-L,L]$ with the origin present & 349,524\\
Growing sequences of shifts, including prefixes & 38,832\\
\bottomrule
\end{tabular}
\end{center}

The diagnostic settings bypass the base case and vary the growth
and deletion thresholds. Every extracted cut is checked directly
against~\eqref{eq:cut}. On the 500 seeded instances, computing $b$
from the modified growth rate required no fallback. A separate stress
test forced $b$ to one or two. When neither a path nor a certificate
was obtained, that local call reverted to direct enumeration. This
occurred 21 times in the solver and 23 times for each list parameter
choice. None of the seven constructed tests used this fallback.
These comparisons do not measure asymptotic performance.

\markhead{Formal scope.}
Lean 4.23.0 checks five results in \texttt{CutCore.lean} on
neighborhood coverage, crossing counts, exceptional increments,
the numerical threshold for reciprocal integer $\alpha$, and prefix
accounting. The nine results in \texttt{Window.lean} include
the period and gcd arguments, preservation of subset witnesses under
both updates, recovery of the interval from a stalled table, and
the arithmetic of the repair bound. The latter file uses only the
standard library. The graph searches, the full algorithm, its
running time and agreement between the proofs and the Python code
have not been formalized.

\end{document}